\documentclass[11pt]{amsart}

\usepackage{amssymb,verbatim}
\usepackage{amsmath,amsfonts}
\usepackage[mathscr]{euscript} 
\usepackage{amsthm}

\usepackage{url}
\usepackage{graphicx} 
\usepackage{enumitem} 

\usepackage{hyperref}

\hypersetup{colorlinks} 
\IfFileExists{bbm.sty}{\usepackage{bbm}}{}
\usepackage{bm} 
\usepackage{mathrsfs} 

\usepackage{cancel} 

\usepackage[colorinlistoftodos]{todonotes}

\RequirePackage{cleveref}
\usepackage{hypcap}
\hypersetup{colorlinks=true, citecolor=darkblue, linkcolor=darkblue}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\newcommand{\darkblue}{\color{darkblue}}

\definecolor{darkred}{rgb}{0.68,0,0}

\definecolor{darkgreen}{rgb}{0,.28,0}

\definecolor{magenta}{rgb}{.36, 0, .36}

\newcommand{\defn}[1]{\emph{\darkblue #1}}

\setlist[enumerate]{
	label=\textnormal{({\roman*})},
	ref={\roman*}}

\makeatletter
\def\th@plain{%
	\thm@notefont{}
	\itshape 
}
\def\th@definition{%
	\thm@notefont{}
	\normalfont 
}
\makeatother

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}

\newtheorem*{claim*}{Claim}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{conv}[thm]{Convention}

\theoremstyle{definition}

\numberwithin{figure}{section}
\numberwithin{equation}{section}

\def\ve{\varepsilon}

\def\cB{\mathcal B}

\def\cA{\mathcal A}

\def\cT{\mathcal T}

\def\<{\langle}
\def\>{\rangle}

\def\0{{\mathbf 0}}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\newcommand{\textsu}[1]{\textup{\textsf{#1}}}

\newcommand{\ComCla}[1]{\textup{\textsu{#1}}}

\newcommand{\sharpP}{\ComCla{\#P}}

\title[Linear extension numbers at height two]
{Linear extension numbers of posets of height two}

\author{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA,  Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{December 31, 2026}

\hypersetup{pdftitle={Linear extension numbers of posets of height two},
 pdfauthor={Igor Pak},urlcolor=darkblue}
\begin{document}

\begin{abstract}
We prove that posets of height two on $n$ elements have exponentially many
distinct linear extension numbers.  Their differences contain an exponentially
long arithmetic progression.  Both results hold for posets of bounded degree
whose cover graphs have arbitrarily large fixed vertex connectivity.
\end{abstract}

\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{Main result}
A \defn{linear extension} of a finite poset~$P$ is a total order on its
elements which respects all relations in~$P$.  Denote by~$e(P)$ the number
of linear extensions of~$P$.  How many different values can~$e(P)$ take
on posets with~$n$ elements?

Kravitz and Sah~\cite[Problem~7.5]{KS21} asked this question for general
posets.  Recall that the \emph{width} and the \emph{height} of a poset
are the maximum sizes of an antichain and a chain, respectively.
We review the exponential lower bound for width two in
Section~\ref{ss:literature}.  In~\cite[Section~5.6]{CP24b}, Chan and
the author noted the lack of a comparable bound for height two.

Let
\[
   \cT_2(n) \, := \,
   \bigl\{e(P) \, : \, |P|=n, \ \text{$P$ has height two}\bigr\}.
\]
For these posets, the \defn{cover graph} has an edge for every pair of
comparable elements.  Connectedness and degrees refer to this graph.
For a set~$S$ of integers, let \ts$S-S:=\{a-b:a,b\in S\}$.

\smallskip

\begin{thm}\label{t:main}
There is a constant~$c>1$ such that, for all sufficiently large~$n$,
\begin{equation}\label{eq:main}
 \bigl|\cT_2(n)\bigr| \, \ge \, c^n .
\end{equation}
Moreover, for some positive integer~$D_n$, we have
\begin{equation}\label{eq:progression}
 \cT_2(n)-\cT_2(n) \, \supseteq \,
 D_n \cdot \bigl\{0,1,\ldots,\lfloor c^{2n}\rfloor\bigr\}.
\end{equation}
Both claims hold for connected posets of maximum degree at most~$30$,
with every minimal element of degree at most four.
\end{thm}

\smallskip

Since \ts$|S-S|\le |S|^2$, \ts the first assertion follows from the second.
In fact, for each difference in~\eqref{eq:progression} we construct two
posets which differ only in the position of one leaf.

\smallskip

\subsection{Idea of the proof}
Our proof is based on a construction of William Bergamo~\cite{Ber26}
for comparing the numbers of linear extensions of two posets of height two.
Bergamo arranges pairs of elements along a path.  Summing over the two
orders within each pair gives an alternating sum which detects whether
a Boolean formula is satisfied.

We give a direct construction for clauses with at most two literals.
By changing only the signs of the literals, we obtain formulas with
any prescribed number~$k$ of solutions between~$0$ and~$2^m-1$.
The corresponding difference of linear extension numbers is~$Dk$,
where the key point is that \emph{the same~$D$ works for all~$k$}.
The proof is self-contained.

In Section~\ref{s:digits} we deduce the theorem from the Main Lemma,
proved in Sections~\ref{s:path} and~\ref{s:clause}.  In Section~\ref{s:copies}
we extend the result to highly connected cover graphs.

\smallskip

\subsection{Related work}\label{ss:literature}
How many elements are needed to realize~$d$ linear extensions at width two?
Kravitz and Sah~\cite[Thm.~1.1]{KS21} proved that
\ts$O(\log d\log\log d)$ \ts elements suffice for every~$d\ge 3$.
They conjectured that \ts$O(\log d)$ \ts elements suffice
\cite[Conj.~7.4]{KS21}.  See also our survey~\cite[Section~12.4, Conj.~12.6]{CP25}.

Let \ts$\mathcal W_2(n)$ \ts be the set of linear extension numbers of
$n$-element posets of width at most two.  Chan and the
author~\cite[Thm.~1.6 and Cor.~1.7]{CP24b} showed that for some~$C>1$,
\emph{almost all} positive integers up to~$C^n$ belong to~$\mathcal W_2(n)$.
The proof combines the continued fraction construction
in~\cite[Prop.~4.1]{KS21} with the density one theorem
of Bourgain and Kontorovich~\cite{BK14}.  In Section~\ref{ss:width}
we give an elementary proof of the exponential lower bound
on~$|\mathcal W_2(n)|$, following~\cite{CKP24}.

The recent proof of Zaremba's conjecture~\cite{Shk26,Zha26}, together
with~\cite[Thm.~1.6]{CP24b}, implies the Kravitz--Sah conjecture.  Indeed, for some~$B>1$ and all sufficiently
large~$n$, we obtain the \emph{full interval} (see Section~\ref{ss:interval})
\begin{equation}\label{eq:widthinterval}
     \mathcal W_2(n) \,\supseteq\, \bigl\{1,2,\ldots,\lfloor B^n\rfloor\bigr\}.
\end{equation}
For width exactly two the interval starts
at~$2$.  At height two even the smallest value exceeds~$B^n$ for large~$n$
(Section~\ref{ss:range}).  The progression~\eqref{eq:progression} gives
an analogue of~\eqref{eq:widthinterval} for \emph{differences}.

\bigskip

\section{Prescribing the number of solutions}\label{s:digits}

A \defn{literal} is a variable~$x\in\{0,1\}$ or its negation~$\neg x=1-x$.
We use \defn{clauses} consisting of one literal or a disjunction of two
literals on distinct variables.  For a list~$\Phi$ of clauses, let~$s(\Phi)$
be the number of assignments satisfying all of them.

\smallskip

\subsection{Binary digits}
Fix \ts$m\ge 1$ \ts and write
\[
 k \,=\, \ve_1+2\ve_2+\ldots+2^{m-1}\ve_m,\qquad
 \ve_i\in\{0,1\}.
\]
We construct a list~$\Phi_k$ on the \ts$2m+1$ variables
\ts$z_0,\ldots,z_m,w_1,\ldots,w_m$.  Require \ts$z_0=0$ \ts and
\ts$z_m=1$ by the clauses \ts$\neg z_0$ \ts and \ts$z_m$.
For \ts$1\le i\le m$, \ts let
\[
  (u_i,v_i)\,=\,
  \begin{cases}
   (z_{i-1},z_i) &\text{if \ $\ve_i=0$,}\\
   (\neg z_{i-1},\neg z_i) &\text{if \ $\ve_i=1$.}
  \end{cases}
\]
Add the two clauses
\begin{equation}\label{eq:bits}
    (u_i\vee\neg v_i) \. , \qquad
    (\neg u_i\vee\neg w_i) \. .
\end{equation}
Only the signs of the literals depend on~$k$.  Every variable occurs at most
three times.

\smallskip

\begin{lemma}\label{l:digits}
For all \ts$0\le k<2^m$, \ts we have \ts$s(\Phi_k)=k$.
\end{lemma}

\begin{proof}
Start with \ts$z_0=0$ \ts and impose \ts$z_m=1$ \ts only at the end.
For \ts$u_i=0$, \ts the clauses~\eqref{eq:bits} force \ts$v_i=0$ \ts and
leave~$w_i$ free.  For \ts$u_i=1$, \ts they force \ts$w_i=0$ \ts and
leave~$v_i$ free.  Thus each assignment has two extensions,
one with \ts$z_i=z_{i-1}$ \ts and one with \ts$z_i=\ve_i$.
When these agree, the two choices of~$w_i$ distinguish the extensions.

Let~$B_i$ count the assignments through step~$i$ with \ts$z_i=1$.
Since there are \ts$2^{i-1}$ \ts assignments before step~$i$, we have
\[
 B_0=0,\qquad B_i \,=\, B_{i-1} \,+\, 2^{i-1}\ve_i \. .
\]
The final condition gives \ts$s(\Phi_k)=B_m=k$, \ts as desired.
\end{proof}

\smallskip

\subsection{From formulas to posets}
We allow the sign of each occurrence of a variable to be chosen independently.

\smallskip

\begin{lemma}[Main Lemma]\label{l:main}
Fix a list of \ts$b_1$ \ts one-literal and \ts$b_2$ \ts two-literal
clauses on \ts$v\ge 1$ \ts variables, each occurring one to three times.
For every integer~$t\ge 0$, there is a real number~$D>0$ such that
for every choice~$\Phi$ of signs there are two posets~$P_0,P_1$
of height two on
\begin{equation}\label{eq:size}
  n \,=\, 2v+4+38b_1+58b_2+t
\end{equation}
elements, satisfying the degree and connectedness conditions in
Theorem~\ref{t:main}, with
\begin{equation}\label{eq:uniform}
    e(P_1)-e(P_0) \,=\, D\cdot s(\Phi).
\end{equation}
The posets differ only in the attachment of a single minimal element of degree one.
\end{lemma}

\smallskip

\begin{proof}[Proof of Theorem~\ref{t:main} assuming Lemma~\ref{l:main}]
Given \ts$n\ge 202$, \ts write \ts$n=120m+82+t$ \ts with \ts\mbox{$0\le t<120$}.
The lists~$\Phi_k$ have \ts$v=2m+1$, \ts$b_1=2$ \ts and \ts$b_2=2m$.
They differ only in signs, so Lemmas~\ref{l:digits} and~\ref{l:main}
give all differences \ts$0,D,2D,\ldots,(2^m-1)D$ \ts with the same~$D>0$.
Taking \ts$k=1$ \ts shows that~$D$ is an integer.  Thus
\begin{equation}\label{eq:exp}
  \bigl|\cT_2(n)\bigr| \,\ge\, 2^{m/2}
  \,=\, 2^{n/240-O(1)}.
\end{equation}
Any fixed \ts$1<c<2^{1/240}$ \ts now gives both assertions for all
sufficiently large~$n$.
\end{proof}

\bigskip

\section{An alternating sum}\label{s:path}

We give a proof of the cancellation identity underlying Bergamo's
construction~\cite[Sections~3--4]{Ber26}.  We first express the number
of linear extensions as an integral.

\smallskip

\subsection{Products of minima}
Let~$P$ have two levels~$V_0,V_1$ of \emph{lower} and \emph{upper}
elements, respectively.  Each lower element lies below a nonempty subset
of~$V_1$, and these are all the strict relations.  Assign independent
uniform random numbers in~$(0,1)$ to the elements of~$P$.  Use the same
letter for an upper element and its value.

Sorting the numbers gives each of the~$n!$ total orders with equal
probability.  Conditional on the upper values, a lower element with
upper neighbors~$y_1,\ldots,y_j$ precedes all its neighbors with probability
\ts$\min(y_1,\ldots,y_j)$.  The events for distinct lower elements are
conditionally independent.  It follows that
\begin{equation}\label{eq:min}
   \frac{e(P)}{n!}\,=\,
   \int_{(0,1)^{V_1}} \ \prod_{x\in V_0} \bigl(\min_{y>x} y\bigr)
        \ \prod_{y\in V_1}dy \. .
\end{equation}
This is Stanley's order polytope formula~\cite[Cor.~4.2]{Sta86} for height two.

We specify a poset by the factors in~\eqref{eq:min}.  Each minimum
gives a separate lower element, even for repeated factors.  In particular,
a factor~$y$ gives a leaf below~$y$.  Moving a leaf from~$p_0$ to~$p_1$
gives a factor~$p_1-p_0$ in the difference of the integrals.

\smallskip

\subsection{Pairs}
For a pair \ts$X=(X_0,X_1)$ \ts of upper elements, denote the sorted values
by \ts$x^-<x^+$.  The \defn{orientation} of~$X$ is the index of its smaller
entry.  We ignore ties, which have probability zero.  To integrate over
a pair, we sum over its two orientations and integrate over
\ts$0<x^-<x^+<1$.  No factor of~$1/2$ occurs, since the two triangles
partition the square up to the diagonal.

Take \ts$d=2$ \ts or \ts$3$ \ts disjoint pairs~$X^1,\ldots,X^d$.
For \ts$0<s\le 1$, \ts let
\begin{equation}\label{eq:H}
 H_s^{\pm} \, := \,
 \prod_{\substack{\eta\in\{0,1\}^d\\(-1)^{d-\sum_i\eta_i}=\pm 1}}
  \min\bigl(X^1_{\eta_1},\ldots,X^d_{\eta_d},s\bigr).
\end{equation}
Thus \ts$H_s^+$ \ts uses the tuples with an even number of zeros,
e.g., \ts$001,010,100,111$ \ts for \ts$d=3$.  Reversing one pair
interchanges \ts$H_s^+$ \ts and \ts$H_s^-$.  The bound~$s$ is an unpaired
upper value, the minimum of two such values, or~$1$, in which case we omit it.

\smallskip

\begin{lemma}\label{l:ratio}
Suppose all orientations are zero.  Let
\ts$v=\max_i x_i^-$ \ts and \ts$w=\min_i x_i^+$, \ts where
\ts$x_i^-<x_i^+$ \ts are the sorted values of~$X^i$.  Then
\begin{equation}\label{eq:ratio}
  R(s) \, := \, \frac{H_s^+}{H_s^-} \,=\,
 \begin{cases}
  1 &\text{if \ $v\ge w$,}\\[1mm]
  \min(s,w)/\min(s,v) &\text{if \ $v<w$.}
 \end{cases}
\end{equation}
In particular, \ts$R(s)$ \ts is nondecreasing in~$s$.
\end{lemma}

\begin{proof}
For \ts$0<u<1$, \ts the number of factors at least~$u$ in~$H_1^+$ minus
the corresponding number in~$H_1^-$ is, in indicator notation,
\[
  \prod_{i=1}^d
  \bigl({\bf 1}_{\{x_i^+\ge u\}}-{\bf 1}_{\{x_i^-\ge u\}}\bigr)
   \,=\, {\bf 1}_{\{v<u\le w\}} .
\]
Thus the two multisets of factors agree if \ts$v\ge w$.
Otherwise the first is obtained from the second by replacing one copy
of~$v$ by~$w$.  Taking the minimum of each factor with~$s$ gives the result.
\end{proof}

\smallskip

\subsection{A path of pairs}\label{ss:path}
Take disjoint pairs \ts$U_i=(U_{i,0},U_{i,1})$ \ts of upper elements,
\ts$0\le i\le L$.  At step~$j$,
use \ts$U_{j-1},U_j$ \ts and possibly one further pair, distinct from
all the~$U_i$.  We may reuse this third pair at other steps.  Let~$F_j$
be one of the two products
\[
      H_s^+ \qquad\text{or}\qquad H_s^+\,H_a^-
      \qquad (0<a\le s\le 1)
\]
on the pairs at this step.  Let~$\delta_j$ be the value of~$F_j$ when all its
orientations are zero minus its value after reversing one pair.
By Lemma~\ref{l:ratio}, we have \ts$\delta_j\ge 0$ \ts in both cases,
since the ratio of the two values is \ts$R(s)$ \ts or \ts$R(s)/R(a)$.

Let \ts$b_i$ \ts be the orientation of~$U_i$, and let \ts$d_i$ \ts be
the positive difference between its entries.  Write~$\alpha_j$ for the
orientation of the third pair at step~$j$, or~$0$ if there is none.
Add a leaf below~$U_{0,1}$ and a final leaf below~$U_{L,1}$ or~$U_{L,0}$.
Fix all values except the orientations of the~$U_i$.  Then
\begin{equation}\label{eq:path}
 \sum_{b_0,\ldots,b_L}
 U_{0,1}\,(U_{L,1}-U_{L,0})\,\prod_{j=1}^L F_j
 \,=\, d_0\,d_L\,(-1)^{\alpha_1+\ldots+\alpha_L}
                  \prod_{j=1}^L \delta_j .
\end{equation}

Indeed, change variables to~$b_0$ and the bits
\ts$c_j\equiv b_{j-1}+b_j\pmod 2$, \ts for \ts$1\le j\le L$.
This is a bijection, and \ts$(-1)^{b_L}=(-1)^{b_0}\prod_j(-1)^{c_j}$.
The terminal difference is \ts$(-1)^{b_L}d_L$.
Summing \ts$(-1)^{b_0}U_{0,1}$ \ts gives~$d_0$.  Since~$F_j$ depends
only on the parity of~$c_j+\alpha_j$, summing \ts$(-1)^{c_j}F_j$
over~$c_j$ gives \ts$(-1)^{\alpha_j}\delta_j$.  This proves~\eqref{eq:path}.

\bigskip

\section{Proof of the Main Lemma}\label{s:clause}

We use one path for the entire list~$\Phi$.  Each variable is represented
by a pair of upper elements, with its orientation giving the value of
the variable.  To each clause we assign a separate auxiliary pair.
Our aim is to make the two orientations of this pair cancel whenever
the clause is false, and give a common positive weight whenever it is true.

\smallskip

\subsection{The steps for one clause}
Consider a clause~$C$ with \ts$h\in\{1,2\}$ \ts literals.  Denote the pairs
for its variables by~$T^1,\ldots,T^h$.  Take two new upper elements~$r,q$
and a new auxiliary pair~$A$.  Append the following steps to the path
in Section~\ref{ss:path}, using the clauses in the given order.

\smallskip

\noindent
{\bf (i)} \ts Use \ts$H_q^+\,H_{\min(r,q)}^-$ \ts on two consecutive path pairs.

\smallskip

\noindent
{\bf (ii)} \ts For each~$T^i$, use \ts$H_r^+$ \ts followed by
\ts$H_1^+\,H_q^-$, \ts with~$T^i$ as the third pair at both steps.

\smallskip

\noindent
{\bf (iii)} \ts Use \ts$H_1^+$ \ts with~$A$ as the third pair.

\smallskip

By~\eqref{eq:path}, the two occurrences of~$T^i$ give no sign, while
the single occurrence of~$A$ gives a minus sign precisely when its
orientation is~$1$.
We may assume that all~$\delta_j$ are positive, since otherwise the
sum in~\eqref{eq:path} vanishes.  We claim that
\begin{equation}\label{eq:window}
   t_i^- \,<\, r \,<\, q \,<\, t_i^+ \qquad (1\le i\le h),
\end{equation}
where \ts$t_i^-<t_i^+$ \ts are the sorted entries of~$T^i$.
Indeed, the first step gives \ts$R(q)>R(\min(r,q))$, \ts so~$r<q$.
At the first step for~$T^i$ we have \ts$R(r)>1$, \ts hence
\ts$t_i^-\le v<r$.  At the second we have \ts$R(1)>R(q)$, \ts hence
\ts$q<w\le t_i^+$.  Here \ts$v,w$ \ts and~$R$ always refer to the pairs
at the step in question.

\smallskip

\subsection{Cancellation}\label{ss:cancel}
For \ts$\eta\in\{0,1\}^h$, \ts let \ts$y_\eta:=\min_{1\le i\le h} T^i_{\eta_i}$.
Choose~$\sigma$ with \ts$\sigma_i=1$ \ts for a positive literal
and \ts$\sigma_i=0$ \ts for a negative literal.  The entry
\ts$T^i_{\sigma_i}$ \ts is the smaller of the pair precisely when
the literal is true.  Thus, by~\eqref{eq:window}, we have
\[
  y_\sigma < r \quad\text{if the clause is true}, \qquad
  y_\sigma > q \quad\text{if the clause is false}.
\]

Consider the product
\begin{equation}\label{eq:B}
 B \,=\, \prod_{j=0}^1 \, \prod_{\eta\in\{0,1\}^h}
              \min(A_j,r,y_\eta) .
\end{equation}
Here \ts$\min(A_j,r,y_\eta)$ \ts represents one lower element with
neighbors \ts$A_j,r,T^1_{\eta_1},\ldots,T^h_{\eta_h}$.
The product~$B$ is invariant under reversing any of the pairs~$A,T^1,\ldots,T^h$.
For the remaining lower elements of~$C$ use the following product
\begin{equation}\label{eq:switch}
 B \cdot \min(A_1,q)\,\min(A_0,r)
 \cdot \frac{\min(A_0,q,y_\sigma)}{\min(A_0,r,y_\sigma)} \. .
\end{equation}
The quotient simply replaces~$r$ by~$q$ in one factor of~$B$.
This replacement is the only place in the construction where the
signs of the literals occur.

If the clause is false, the product~\eqref{eq:switch} reduces to
\ts$B\min(A_1,q)\min(A_0,q)$.  It is symmetric in~$A_0,A_1$ and thus
cancels in the alternating sum.  If the clause is true, the quotient
is~$1$.  Since the orientation zero has \ts$A_0=a^-<a^+=A_1$,
the alternating sum gives
\begin{equation}\label{eq:success}
 \Psi_C \, := \, B \, \bigl(\min(a^+,q)\,\min(a^-,r)
         - \min(a^-,q)\,\min(a^+,r)\bigr) .
\end{equation}
This is nonnegative since \ts$\min(x,q)/\min(x,r)$ \ts is nondecreasing
in~$x$.  It is positive when \ts$a^-<r<q<a^+$.
In particular, \ts$\Psi_C$ \ts is the same whether one or both literals
of a two-literal clause are true.

\smallskip

\subsection{The common factor}
Let~$P_j$ be the poset with final leaf below~$U_{L,j}$, for~$j=0,1$.
For now, take~$t=0$.  In the difference of the integrals~\eqref{eq:min},
fix the unpaired values and the sorted entries of all pairs.
Sum over the path orientations by~\eqref{eq:path}, then over the
auxiliary orientations.  The latter sums factor since each auxiliary
pair belongs to just one clause.  By Section~\ref{ss:cancel}, the result
is zero if any clause fails, and otherwise equals
\[
 W \, := \, d_0\,d_L \, \prod_{j=1}^L \delta_j \,
           \prod_{C\in\Phi} \Psi_C \. .
\]
This also holds if some \ts$\delta_j=0$, \ts since then both sides
vanish.  Neither the~$\delta_j$ nor the~$\Psi_C$ depend on the assignment
or the signs.  Summing over the variable orientations thus gives
\ts$W\cdot s(\Phi)$.

We have \ts$W\ge 0$.  To see that its integral is positive, take all
smaller entries in \ts$(0,\frac14)$, \ts all~$r$ in
\ts$(\frac14,\frac12)$, \ts all~$q$ in \ts$(\frac12,\frac34)$, \ts and
all larger entries in \ts$(\frac34,1)$.  By~\eqref{eq:ratio}, every
\ts$\delta_j$ \ts is positive throughout this open set, as is every
factor~$\Psi_C$.  Integrating over the triangles for the pairs and
the unit intervals for the unpaired values gives~\eqref{eq:uniform}
with \ts$D=n!\int W>0$.

For \ts$t>0$, \ts attach a path \ts$r>x_1<x_2>x_3<\ldots$ \ts ending at~$x_t$
to~$r$ in the first clause.  Conditional on~$r$, the new inequalities
hold with positive probability, since all odd-indexed values can lie
below~$r/2$ and all even-indexed values above~$r/2$.  This probability
multiplies~$W$ by a factor depending only on~$r$ and~$t$, so the same
argument applies with the new value of~$n$.

\smallskip

\subsection{Size and degrees}
Start with the \ts$2v$ \ts variable elements, \ts$U_0$ \ts and two leaves.
A clause of size~$h$ adds \ts$r,q,A_0,A_1$ \ts and \ts$2h+2$ \ts path pairs.
Steps~{\rm (i)--(iii)} add \ts$4+12h+4$ \ts lower elements
and~\eqref{eq:switch} adds \ts$2^{h+1}+2$ \ts more.  The totals are~$38$
for~$h=1$ and~$58$ for~$h=2$, giving~\eqref{eq:size}.

Each lower element has at most four neighbors.  In~{\rm (i)} all minima
involve~$q$.  In~{\rm (ii), (iii)} any two entries from different pairs
share a lower neighbor by~\eqref{eq:H}.  Thus each step is connected.
Consecutive steps share a pair and every variable occurs, proving connectedness.

Each entry of a path pair has at most four neighbors per step and at most
one leaf.  An auxiliary element has degree at most \ts$3+2^h\le 7$.
The degrees of~$r,q$ are at most \ts$4+4h+(2^{h+1}+2)+1\le 23$,
including the extra path.  Each entry of a variable pair has at most
\ts$2+4+2^h\le 10$ \ts neighbors per occurrence, hence degree at most~$30$.
This proves the Main Lemma.
\hfill$\square$

\bigskip

\section{Replacing elements by copies}\label{s:copies}

\subsection{Exact covers}
Arenas, Schild and Subercaseaux~\cite[Section~4]{ASS26} recently gave
a new proof of the $\sharpP$-completeness of counting linear extensions
at height two~\cite[Thm.~1]{DP20}.  We first derive their formula.

Let~$\cA$ be a family of triples with union~$U$.  For an integer~$q\ge 1$,
form a poset~$P_{\cA,q}$ with a lower element for each triple and~$q$
upper elements for each~$u\in U$.  Each triple lies below all copies of
its three members.  Let \ts$N=|\cA|+q|U|$ \ts and
\begin{equation}\label{eq:rec}
 F_{\cA}(q) \, := \, \frac{e(P_{\cA,q})}{N!}
 \,=\, \frac{1}{|\cA|+q|U|}\,
           \sum_{S\in\cA} F_{\cA\setminus\{S\}}(q), \qquad F_\varnothing(q)=1 ,
\end{equation}
where the recurrence holds for nonempty families.  Indeed, a linear extension
begins with a triple~$S$.  After deleting~$S$, isolated elements do not
affect the probability.  Thus~$F_{\cA}$ is a rational function.

For \ts$|U|=3h$, \ts let \ts$a(\cA)$ \ts count \defn{exact covers},
i.e., partitions of~$U$ into triples in~$\cA$.  Then
\begin{equation}\label{eq:limit}
 \lim_{q\to-1/3}\,(1+3q)^h\,F_{\cA}(q) \,=\, a(\cA).
\end{equation}
Indeed, expand~\eqref{eq:rec} over all orders of removal of the triples.
With~$i$ triples left and union of size~$u_i$, the denominator
\ts$i+qu_i$ \ts vanishes at \ts$q=-1/3$ \ts precisely when the remaining
triples are disjoint.  Thus only orders ending in an exact cover survive.
For these, \ts$u_i=\min(3i,3h)$, \ts giving a contribution of
\ts$1/(h!\,(|\cA|-h)!)$ \ts per order, hence one per cover.

Multiplying~$F_{\cA}(q)$ by \ts$\prod_{i=1}^{|\cA|}\prod_{j=1}^{|U|}(i+qj)$
gives a polynomial of degree at most~$|\cA||U|$.  Thus interpolation
recovers~\eqref{eq:limit} from counts for posets of different sizes.
For fixed~$h$, distinct limits distinguish the rational functions, but the
values at a given~$q$ can coincide.  Here are examples from~\eqref{eq:rec},
with \ts$ijk$ \ts denoting \ts$\{i,j,k\}$.
\[
\renewcommand{\arraystretch}{1.16}
\begin{array}{l@{\qquad}c@{\qquad}r}
 \cA & a(\cA) & e(P_{\cA,1})\\ \hline
 \{123,124,135,136,234,456\}&1&1\,191\,360\\
 \{123,124,135,145,236,246\}&2&1\,191\,360\\[1mm]
 \{123,145,246,456\}&1&36\,960\\
 \{123,124,156,456\}&1&36\,900
\end{array}
\]
Conversely, the last two families~$\cA,\cB$ have the same unique exact cover
\ts$\{123,456\}$.  Yet for \emph{every} positive integer~$q$,
\eqref{eq:rec} gives
\[
 F_{\cA}(q)-F_{\cB}(q)
 \,=\, \frac{2}{(1+3q)(4+6q)}
 \left(\frac{1}{2+4q}-\frac{1}{2+5q}\right)
 \left(\frac{1}{3+5q}-\frac{1}{3+6q}\right) \,>\,0 .
\]
Indeed, in both families the six pairwise union sizes are
\ts$4,4,5,5,5,6$.  Only deleting~$123$ first leaves a union of size five.
The remaining pairwise union sizes are \ts$4,4,5$ \ts in~$\cA$ and
\ts$4,5,5$ \ts in~$\cB$.

\smallskip

\subsection{Connectivity}
We can make copies because the cancellation in Section~\ref{s:clause}
holds before integration.  A graph on more than~$s$ vertices is
\defn{$s$-connected} if it stays connected after deleting fewer than~$s$ vertices.

\smallskip

\begin{cor}\label{c:conn}
Fix an integer \ts$s\ge 1$ \ts and \ts$1<c<2^{1/(240s)}$.  For all sufficiently
large~$n$, both~\eqref{eq:main} and~\eqref{eq:progression} hold for
posets with $s$-connected cover graphs of maximum degree at most~$30s$.
\end{cor}

\begin{proof}
Write \ts$n=sN+b$, \ts where \ts$0\le b<s$.  Start with the pairs of
$N$-element posets in the proof of Theorem~\ref{t:main}.
Replace each element by~$s$ incomparable copies, with \ts$s+b$ \ts copies
for~$r$ in the first clause.  Each old edge gives all edges between the
corresponding sets of copies.  After deleting fewer than~$s$ vertices,
each set still has a representative, so the graph stays connected.
An upper vertex has degree at most~$30s$, and a lower vertex has degree
at most~$4s+b$.

For each upper element~$y$, let~$Y_y$ be the minimum of the random
values of its copies.  The~$s$ copies of a lower element~$x$ give the
factor \ts$(\min_{y>x}Y_y)^s=\min_{y>x}Y_y^s$.  Thus we recover the integrand
in~\eqref{eq:min} with independent upper values \ts$Y_y^s$.
Their densities are positive on~$(0,1)$ and identical within each pair,
since~$r$ is unpaired.  The two orientations still have equal weights, so
the cancellation and positivity arguments apply unchanged.  This gives
the same progression length with a new common difference, integral by
taking \ts$k=1$.  Apply~\eqref{eq:exp} with \ts$N=\lfloor n/s\rfloor$.
\end{proof}

\bigskip

\section{Final remarks}\label{s:fin}

\subsection{The range at height two}\label{ss:range}
For~$P$ of height two with~$|P|=n$,
\ts$\lfloor n/2\rfloor!\,\lceil n/2\rceil!\le e(P)\le n!$.
Indeed, listing the minimal elements first allows arbitrary orders
within both groups.  Thus \ts$n\sim\log k/\log\log k$ \ts for
\ts$k=e(P)\to\infty$.  In particular, \ts$e$ \ts is \emph{concise}
in the sense of~\cite[Def.~5.7]{CP24a}, since every value~$k$ in the range
is attained on a poset of size polynomial in~$\log k$.

Chan and the author~\cite[Conj.~5.17]{CP24a} conjectured that the range
contains every sufficiently large integer.  See also~\cite[Conj.~12.7]{CP25}.
Taking \ts$n=\lfloor\log X/\log\log X\rfloor$, \ts we have
\ts$n!\le n^n\le X$ \ts for large~$X$.  Thus~\eqref{eq:exp} gives
\[
 \left|\left(\bigcup_{n\ge 2}\cT_2(n)\right)\cap [1,X]\right|
 \,\ge\, \exp\left(\Omega\left(\frac{\log X}{\log\log X}\right)\right).
\]
Can one obtain a lower bound of \ts$X^\gamma$ \ts for some~$\gamma>0$?

\smallskip

\subsection{Divisibility}
The common difference in~\eqref{eq:progression} can be quite large.
Suppose a poset of height two without isolated elements has~$a$ lower
and~$b$ upper elements, with \ts$a\ge b$.  Fix the order of the upper
elements and the set of lower elements in each of the~$b$ gaps preceding
them.  For gap sizes \ts$r_1,\ldots,r_b$, \ts each feasible choice gives
\ts$\prod_i r_i!$ \ts linear extensions, divisible by
\ts$2^{\lceil(a-b)/2\rceil}$ \ts since \ts$\sum_i\lfloor r_i/2\rfloor\ge(a-b)/2$.

In our construction for \ts$t=0$, \ts we have \ts$a=84m+54$ \ts and
\ts$b=36m+28$.  Thus \ts$2^{24m+13}$ \ts divides both extension numbers for every~$k$.  Taking \ts$k=1$ \ts shows that it
also divides~$D$.  For the enumeration of posets of height two with an odd
number of linear extensions, see Soukup~\cite[Thm.~1.5]{Sou23}.

\smallskip

\subsection{An elementary bound for width two}\label{ss:width}
We prove
\begin{equation}\label{eq:width}
    2^{(n-1)/2} \,\le\, \bigl|\mathcal W_2(n)\bigr| \,\le\, 2^{n-1}.
\end{equation}
The upper bound follows since there are at most two choices at each
step of a linear extension, and the last step is forced.  For the elementary
proof sought in~\cite[Section~5.6]{CP24b}, we count \emph{pairs} of values
as in the proof of Chan, Kontorovich and the author~\cite[Section~3.2]{CKP24}
for spanning trees of planar graphs.

Let~$P$ have width two with minimal elements~$x,y$.  Write~$P-x$ for
the poset obtained by deleting~$x$.  Associate to~$(x,y)$ the pair
\ts$(a,b)=(e(P-x),e(P-y))$.  Since each linear extension starts
with~$x$ or~$y$, we have \ts$e(P)=a+b$.
Adjoin~$z$ incomparable with~$x$ and below all other elements.
The width remains two.  The minima~$(x,z)$ give~$(a,a+b)$, since after
deleting~$x$ the element~$z$ must come first.  Similarly, keeping~$y$
minimal gives~$(a+b,b)$ for~$(z,y)$.

Start with~$(1,1)$ from a two-element antichain.  Each step doubles the
number of pairs, since the larger entry identifies the last choice and
subtraction recovers the preceding pair.  After~$n-1$ steps, deleting
either minimum leaves~$n$ elements.  Thus \ts$\mathcal W_2(n)^2$ \ts
contains at least~$2^{n-1}$ pairs, as desired.

\smallskip

\subsection{Zaremba's conjecture and the full interval}\label{ss:interval}
Shkredov~\cite[Cor.~1]{Shk26} proved Zaremba's conjecture~\cite[p.~76]{Zar72}
for squarefree denominators.  Zhang~\cite[Thm.~1.2]{Zha26} extended his
method to all denominators.  Thus for each~$d\ge 2$ there is a reduced fraction
\[
    \frac{a}{d}\,=\,[0;b_1,\ldots,b_\ell], \qquad 1\le b_i\le A ,
\]
where~$A$ is an absolute constant.

The Euclidean algorithm by subtraction
takes \ts$b_1+\ldots+b_\ell$ \ts steps from~$(a,d)$ to a pair with a zero
entry.  The first step gives~$(a,d-a)$ and the penultimate pair is~$(1,1)$.
Reversing the intervening steps as in Section~\ref{ss:width} gives a poset
with \ts$a+(d-a)=d$ \ts linear extensions on \ts$b_1+\ldots+b_\ell$ \ts elements,
as in~\cite[Thm.~1.6]{CP24b}.  For example, \ts$3/8=[0;2,1,2]$ \ts gives
\ts$(1,1)\to(1,2)\to(3,2)\to(3,5)$.

The denominators of the convergents grow at least as fast as the Fibonacci
numbers, so \ts$\sum_i b_i\le A\ell=O(\log d)$.  Adjoining a largest
element preserves both width and the number of linear extensions.
Since a chain realizes~$1$, this proves~\eqref{eq:widthinterval}.

\bigskip

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6 Pro in response to a single
prompt.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.
}

\newpage
{\footnotesize
\begin{thebibliography}{abcdefgh}

\bibitem[ASS26]{ASS26}
Marcelo~Arenas, Mar\'{\i}a Alejandra~Schild and Bernardo~Subercaseaux,
Hardness of counting orderings: taking gadget amplification to the limit,
preprint (2026), 47~pp.,
\href{https://arxiv.org/abs/2606.29157}{\texttt{arXiv:2606.29157}}.

\bibitem[Ber26]{Ber26}
William~Bergamo, \href{https://doi.org/10.83249/52jf-qy22}{Comparing linear extension counts at height two},
preprint (2026), 8~pp.

\bibitem[BK14]{BK14}
Jean~Bourgain and Alex~Kontorovich, On Zaremba's conjecture,
\emph{Ann.\ of Math.}~\textbf{180} (2014), 137--196.

\bibitem[CKP24]{CKP24}
Swee~Hong Chan, Alex~Kontorovich and Igor~Pak, Spanning trees and continued fractions,
to appear in \emph{Israel J.\ Math.}, 21~pp.,
\href{https://arxiv.org/abs/2411.18782}{\texttt{arXiv:2411.18782}}.

\bibitem[CP24a]{CP24a}
Swee~Hong Chan and Igor~Pak, Computational complexity of counting coincidences,
\emph{Theoret.\ Comput.\ Sci.}~\textbf{1015} (2024), Paper No.~114776, 19~pp.

\bibitem[CP24b]{CP24b}
Swee~Hong Chan and Igor~Pak, Linear extensions and continued fractions,
\emph{European J.\ Combin.}~\textbf{122} (2024), Paper No.~104018, 15~pp.

\bibitem[CP25]{CP25}
Swee~Hong Chan and Igor~Pak, Linear extensions of finite posets,
\emph{EMS Surv.\ Math.\ Sci.}, \href{https://doi.org/10.4171/EMSS/97}{online first}
(2025), to appear in print.

\bibitem[DP20]{DP20}
Samuel~Dittmer and Igor~Pak, Counting linear extensions of restricted posets,
\emph{Electron.\ J.\ Combin.}~\textbf{27} (2020), no.~4, Paper~4.48, 13~pp.

\bibitem[KS21]{KS21}
Noah~Kravitz and Ashwin~Sah, Linear extension numbers of $n$-element posets,
\emph{Order}~\textbf{38} (2021), 49--66.

\bibitem[Shk26]{Shk26}
Ilya~D.~Shkredov, On some results of Korobov and Larcher and Zaremba's
conjecture, preprint (2026), 41~pp.,
\href{https://arxiv.org/abs/2603.14116}{\texttt{arXiv:2603.14116}}.

\bibitem[Sou23]{Sou23}
David~Soukup, Complexity of sign imbalance, parity of linear extensions, and
height $2$ posets, preprint (2023), 9~pp.,
\href{https://arxiv.org/abs/2311.02203}{\texttt{arXiv:2311.02203}}.

\bibitem[Sta86]{Sta86}
Richard~P.~Stanley, Two poset polytopes,
\emph{Discrete Comput.\ Geom.}~\textbf{1} (1986), 9--23.

\bibitem[Zar72]{Zar72}
Stanis{\l}aw~K.~Zaremba, La m\'ethode des ``bons treillis'' pour le calcul
des int\'egrales multiples (in French), in \emph{Applications of Number Theory
to Numerical Analysis}, Academic Press, New York, 1972, 39--119.

\bibitem[Zha26]{Zha26}
Xin~Zhang, Expansion in $\mathrm{SL}_2(\mathbb Z/q\mathbb Z)$ and Zaremba's
conjecture, preprint (2026), 13~pp., \\ \href{https://arxiv.org/abs/2605.02518}{\texttt{arXiv:2605.02518}}.

\end{thebibliography}
}
\end{document}